\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage{enumitem}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\usepackage{xurl}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbf Z}
\newcommand{\Q}{\mathbf Q}
\newcommand{\R}{\mathbf R}
\newcommand{\C}{\mathbf C}

\newcommand{\OO}{\mathcal O}
\newcommand{\cA}{\mathcal A}
\newcommand{\cN}{\mathcal N}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\ch}{\operatorname{ch}}
\newcommand{\Hol}{\operatorname{Hol}}
\newcommand{\NS}{\operatorname{NS}}

\newcommand{\PU}{\mathrm{PU}}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\U}{\mathrm{U}}
\newcommand{\PGL}{\mathrm{PGL}}

\newcommand{\E}{\mathbf E}
\hypersetup{pdftitle={Stable bundles on simply connected Kahler surfaces have a quadratic discriminant gap},pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode; Claude Opus 5.5 (Anthropic) at effort max}}
\title{Stable bundles on simply connected K\"ahler surfaces have a quadratic discriminant gap}
\author{\begin{tabular}{c}
GPT-6 Astra (OpenAI), ChatGPT Pro mode\\
Claude Opus 5.5 (Anthropic) at effort max
\end{tabular}}
\date{10 December 2026}
\begin{document}
\maketitle
\begin{abstract}
On a simply connected compact K\"ahler surface, every stable torsion-free sheaf of rank $r\ge2$ has discriminant at least $\sigma r^2$ for a positive geometric constant. A polystable bundle with sufficiently small normalized discriminant contains a line bundle with multiplicity arbitrarily close to its rank. The proof combines a rank-uniform comparison of endomorphism heat traces with Riemann--Roch. For a polarized surface with finite fundamental group, we determine exactly the slopes where the Le Potier function meets the Bogomolov--Gieseker parabola and prove a uniform gap elsewhere. If the profinite completion is infinite, finite covers yield stable bundles of unbounded rank with discriminant at most linear in the rank and slopes tending to zero from both sides.
\end{abstract}

\section{Results}
For a torsion-free coherent sheaf $E$ of rank $r\ge1$ on a compact complex surface we write
\[
 \Delta(E)=2r\,c_2(E)-(r-1)\,c_1(E)^2 .
\]
If $E$ is semistable with respect to some K\"ahler class, then $\Delta(E)\ge0$ (Bogomolov \cite{Bogomolov}, L\"ubke \cite[\S1, p.~133]{Luebke}). For a locally free $E$ one has $c_2(\End E)=\Delta(E)$, so that $\Delta(E)/r^2$ is the second Chern number of $\End E$ per unit of its rank. For torsion-free $E$, the identity for the double dual and additivity of the Chern character give $\Delta(E)=c_2(\End E^{**})+2r\,\ell(E^{**}/E)$.

Nakashima's strong Bogomolov inequality asks for a positive lower bound for $\Delta(E)/r^2$, depending only on the polarized variety, for stable bundles of rank $r\ge2$ \cite[Definition~2.1]{NakashimaCY}. The following theorem establishes such a bound on every simply connected compact K\"ahler surface.

\begin{mainthm}\label{thm-gap}
Let $(S,\omega)$ be a compact K\"ahler surface with $\pi_1(S)=1$. For every $\eta\in(0,\frac12)$ there is $\delta>0$, depending only on $(S,\omega)$ and $\eta$, with the following property. If $E$ is an $\omega$-polystable holomorphic vector bundle of rank $r$ with $\Delta(E)<\delta r^2$, then
\[
 E\simeq L^{\oplus m}\oplus E',\qquad L\text{ a line bundle},\quad m\ge(1-\eta)r .
\]
In particular there is $\sigma=\sigma(S,\omega)>0$ such that $\Delta(E)\ge\sigma r^2$ for every $\omega$-stable torsion-free sheaf $E$ of rank $r\ge2$.
\end{mainthm}

For a polarized projective surface $(S,H)$ put $\mu_H(E)=H\cdot c_1(E)/(H^2\rk E)$. Fu, Li and Zhao define the Le Potier function $\Phi_{S,H}\colon\R\to\R$ by
\[
 \Phi_{S,H}(x)=\limsup_{\mu\to x}\ \sup\Bigl\{\frac{\ch_2(F)}{H^2\rk F}\ :\ F\ \mu_H\text{-semistable torsion-free},\ \mu_H(F)=\mu\Bigr\},
\]
where $\mu=x$ is allowed. It is upper semicontinuous, $\Phi_{S,H}(x)\le x^2/2$, and $\Phi_{S,H}(0)=0$ because of $\OO_S$ \cite[Definition~3.1 and Proposition~3.2]{FLZ}.

\begin{mainthm}\label{thm-lepotier}
Let $(S,H)$ be a polarized smooth complex projective surface.
\begin{enumerate}[label=(\roman*)]
\item Suppose that $\pi_1(S)$ is finite, of order $N$, with universal cover $f\colon\tilde S\to S$. There is $\sigma>0$ such that $\Delta(E)\ge\sigma r^2$ for every $\mu_H$-stable torsion-free sheaf $E$ of rank $r$, with the exception of the locally free sheaves $E$ for which $f^*E\simeq L^{\oplus r}$ with a line bundle $L$ on $\tilde S$; for these $r\le\sqrt N$ and $\Delta(E)=0$. Let $e$ be the largest integer by which $c_1(f^*H)$ is divisible in $\NS(\tilde S)$. There is $\sigma'>0$ with
\[
 \Phi_{S,H}(x)=\frac{x^2}2\quad\text{for }x\in\tfrac1e\Z,\qquad\quad \Phi_{S,H}(x)\le\frac{x^2}2-\sigma'\quad\text{for }x\in\R\setminus\tfrac1e\Z .
\]
In particular $\Phi_{S,H}$ is not continuous at $0$.
\item If the profinite completion of $\pi_1(S)$ is infinite, there are constants $m,B>0$ depending only on $(S,H)$ and $\mu_H$-stable vector bundles $W$ of unbounded ranks $s$ with
\[
 -m/s\le\mu_H(W)<0,\qquad 0\le\Delta(W)\le Bs.
\]
In particular $\limsup_{x\to0^-}\Phi_{S,H}(x)=\limsup_{x\to0^+}\Phi_{S,H}(x)=0$, and no positive quadratic lower bound for the discriminant can hold in all sufficiently large ranks.
\end{enumerate}
\end{mainthm}

So for a surface with residually finite fundamental group, $\limsup_{0\ne x\to0}\Phi_{S,H}(x)<\Phi_{S,H}(0)$ if and only if $\pi_1(S)$ is finite.
The case of an infinite fundamental group with finite profinite completion is not decided by these assertions.

\subsection{Earlier work and sharpness}
Mukai's simple semihomogeneous bundles on abelian surfaces have $\Delta=0$ \cite[Proposition~6.12, p.~266]{Mukai} and unbounded ranks \cite[Theorem~7.11 and Corollary~7.12, pp.~271--272]{Mukai}. They are Gieseker stable \cite[Proposition~6.16, p.~267]{Mukai}, hence slope semistable. In a slope Jordan--H\"older filtration, the discriminant decomposition and the Hodge index theorem force every factor to have zero discriminant and the same normalized numerical first Chern class. Their reduced Hilbert polynomials therefore agree, so a proper first factor would contradict Gieseker stability. Thus these bundles are also slope stable. Theorem~\ref{thm-lepotier}(ii) gives a weaker, linear bound on every polarized surface with infinite profinite completion, without a semihomogeneous hypothesis.

The quadratic exponent in Theorem~\ref{thm-gap} is optimal on projective surfaces. Ein, Lazarsfeld and Mustopa prove that for $d\gg0$ the kernel $M_d$ of $H^0(S,\OO(dH))\otimes\OO_S\to\OO(dH)$ is $\mu_H$-stable \cite[Theorem~A]{ELM}. With $r=\rk M_d$, one has $r\sim d^2H^2/2$ and $\Delta(M_d)=(r+1)d^2H^2\sim2r^2$. Thus the exponent cannot be raised, and the coefficient in this normalization cannot exceed $2$.

Fu, Li and Zhao conjectured that $\Phi_{S,H}$ is not continuous at $0$ when $H^1(S,\OO_S)=0$ \cite[\S4.4, conjecture following Question~4.11]{FLZ}. Dell found that $\Phi_{S,H}(x)=x^2/2$ for suitable polarizations on Beauville-type surfaces $(C_1\times C_2)/G$, which have zero irregularity and infinite residually finite fundamental group \cite[Theorem~4.18 and Example~4.19]{Dell}. Theorem~\ref{thm-lepotier} proves the conjecture for finite fundamental groups and gives the opposite punctured limit when the profinite completion is infinite. Its finite-case proof uses Dell's invariance of the Le Potier function under a free finite group quotient \cite[Proposition~4.11]{Dell}.

\subsection{The idea}
Suppose first that $\Delta(E)=0$ for a stable vector bundle $E$. The Hermite--Einstein connection is then projectively flat, and $\pi_1(S)=1$ makes $\End E$ trivial, so $r=1$. Now suppose only that $\Delta(E)/r^2$ is small. The curvature of the induced $\PU(r)$-connection is small in $L^2$ for the matrix norm $|a|^2=r^{-1}\tr(aa^*)$. Products of arbitrary matrices in this norm incur a rank-dependent constant, whereas multiplication by a unitary matrix is isometric. We therefore use radial parallel transport and average over the centres of the coordinate balls. Since $\pi_1(S)=1$, the bundle $\End E$ looks like the trivial bundle $S\times M_r(\C)$ up to a set of directions whose proportion is small. This gives a comparison of normalized heat traces at each fixed positive time. For the $\bar\partial$-Laplacian on $(0,2)$-forms this gives $h^2(\End E)\le(p_g+\varepsilon)r^2$, whereas Riemann--Roch gives $h^0(\End E)+h^2(\End E)\ge(1+p_g)r^2-\Delta(E)$. So $h^0(\End E)\ge(1-2\varepsilon)r^2$.

\section{Connections with small normalized curvature}\label{sec-heat}
Let $(M,g)$ be a closed connected Riemannian manifold. Let $P$ be a principal $\PU(r)$-bundle over $M$ and $\cA=P\times_{\PU(r)}M_r(\C)$ the associated bundle of matrix algebras, with the Hermitian metric
\[
 \langle a,b\rangle=\tfrac1r\tr(ab^*),\qquad |a|^2=\langle a,a\rangle ,
\]
so that $|u|=1$ for unitary $u$, and $|uav|=|a|$ for unitary $u,v$. A connection $A$ on $P$ induces a metric covariant derivative $\nabla=\nabla_A$ on $\cA$ by derivations, and its curvature is a $2$-form $F=F_A$ with values in the trace-free skew-hermitian elements of $\cA$; we use $|F|^2=\sum_{i<j}|F_{ij}|^2$ in orthonormal frames of $M$. Put
\[
 \kappa(A)=\Bigl(\int_M|F_A|^2\,dv\Bigr)^{1/2},\qquad L_A=\tfrac12\nabla^*\nabla\ \text{ on }L^2(M,\cA),\qquad L_0=\tfrac12d^*d\ \text{ on }L^2(M).
\]
Constants written $C$ depend on $(M,g)$ and on finitely many choices made once for $(M,g)$, never on $r$, $P$ or $A$.

\begin{proposition}\label{prop-lower}
Suppose $\pi_1(M)=1$. For all $t>0$ and $\varepsilon>0$ there is $\kappa_0>0$, depending only on $(M,g)$, $t$ and $\varepsilon$, such that for every $r\ge1$ and every $\PU(r)$-connection $A$ with $\kappa(A)\le\kappa_0$,
\[
 r^{-2}\Tr e^{-tL_A}\ \ge\ \Tr e^{-tL_0}-\varepsilon .
\]
\end{proposition}

The main point is to make the curvature estimate independent of the matrix size. We average radial gauges over both endpoints, align their transitions using simple connectivity, and glue them into a contraction from scalar test functions tensored with matrices. An average over a matrix basis then compares the low-energy spectral mass without requiring a pointwise small-curvature bound.

\begin{proof}
\emph{Step 1: local gauges.} Choose $\rho>0$ so small that geodesic balls of radius $\rho$ are strongly convex and geodesic balls of radius $4\rho$ are normal coordinate balls, and cover $M$ by finitely many open balls $B_1,\dots,B_m$ of radius $\rho$. Each $B_j$ lies in a normal coordinate ball about each of its points. Every non-empty intersection of them is geodesically convex, hence contractible, so the nerve $\cN$ of the cover is homotopy equivalent to $M$ and $\pi_1(\cN)=1$. For $y\in B_j$ trivialize $P$ over $B_j$ by parallel transport along the geodesics issuing from $y$. In normal coordinates $z=(z^i)$ at $y$ the connection form $a^y$ of this trivialization satisfies $z^ia^y_i(z)=0$ and
\[
 a^y_k(z)=\int_0^1\tau z^iF_{ik}(\tau z)\,d\tau .
\]
Let $\gamma_{yx}\colon[0,1]\to B_j$ be the geodesic from $y$ to $x$. Then $|a^y(x)|^2\le C\int_0^1|F|^2(\gamma_{yx}(\tau))\,d\tau$ by the Cauchy--Schwarz inequality. We integrate over $x$ and $y$ and use the following estimate, in which $V$ is any non-empty intersection of balls $B_j$ and $\phi\ge0$ a function on $V$:
\begin{equation}\label{eq-average}
 \int_V\int_V\int_0^1\phi(\gamma_{yx}(\tau))\,d\tau\,dx\,dy\ \le\ C\int_V\phi\,dv .
\end{equation}
It holds because $V$ is convex and because the substitution $x\mapsto\gamma_{yx}(\tau)$ with $y$ fixed, for $\tau\ge\frac12$, and the substitution $y\mapsto\gamma_{yx}(\tau)$ with $x$ fixed, for $\tau\le\frac12$, are injective with Jacobian bounded below. Hence $\int_{B_j}\int_{B_j}|a^y(x)|^2dx\,dy\le C\kappa^2$, with $\kappa=\kappa(A)$, and there is $y_j\in B_j$ for which the connection form $a_j:=a^{y_j}$ satisfies
\begin{equation}\label{eq-gauge}
 \int_{B_j}|a_j|^2\,dv\le C\kappa^2 .
\end{equation}
The trivialization gives isometric $*$-isomorphisms $s_j(x)\colon M_r(\C)\to\cA_x$ for $x\in B_j$, with $\nabla(s_j(X))=s_j(dX+[a_j,X])$ for functions $X\colon B_j\to M_r(\C)$.

\emph{Step 2: transition functions.} On $V_{jk}=B_j\cap B_k\ne\emptyset$ write $s_k(X)=s_j(g_{jk}Xg_{jk}^{-1})$ with smooth $g_{jk}\colon V_{jk}\to\SU(r)$, $g_{kj}=g_{jk}^{-1}$; the lift to $\SU(r)$ exists because $V_{jk}$ is contractible. Comparing $\nabla s_k(X)$ for constant $X$ in the two gauges gives $dg_{jk}=g_{jk}a_k-a_jg_{jk}$, so $|dg_{jk}|\le|a_j|+|a_k|$. For $x,y\in V_{jk}$ we have $|g_{jk}(x)-g_{jk}(y)|^2\le C\int_0^1|dg_{jk}|^2(\gamma_{yx}(\tau))\,d\tau$. So \eqref{eq-average} and \eqref{eq-gauge} give, with the mean value $\bar g_{jk}\in M_r(\C)$, $\|g_{jk}-\bar g_{jk}\|_{L^2(V_{jk})}\le C\kappa$. Some value $u_{jk}:=g_{jk}(x_{jk})\in\U(r)$ satisfies $|u_{jk}-\bar g_{jk}|\le C\kappa$. We make this choice for $j<k$, put $u_{kj}=u_{jk}^{-1}$ and $u_{jj}=1$, and have for all $j,k$
\begin{equation}\label{eq-const}
 \|g_{jk}-u_{jk}\|_{L^2(V_{jk})}\le C\kappa .
\end{equation}
On a non-empty triple intersection $V_{jkl}$ one has $g_{jk}g_{kl}=\zeta g_{jl}$ with a constant $\zeta=\zeta_{jkl}\in\C$, $\zeta^r=1$. The volumes of these finitely many sets are bounded below, so by \eqref{eq-const} there is $x\in V_{jkl}$ at which $|g_{jk}-u_{jk}|$, $|g_{kl}-u_{kl}|$ and $|g_{jl}-u_{jl}|$ are all at most $C\kappa$. By the invariance of the norm,
\[
 |u_{jk}u_{kl}-\zeta u_{jl}|\le|u_{jk}-g_{jk}(x)|+|u_{kl}-g_{kl}(x)|+|g_{jl}(x)-u_{jl}|\le C\kappa .
\]
Thus, for the bi-invariant metric $d(u,v)=\min_{|\lambda|=1}|u-\lambda v|$ on $\PU(r)$,
\begin{equation}\label{eq-cocycle}
 d(u_{jk}u_{kl},u_{jl})\le C\kappa .
\end{equation}

\emph{Step 3: the cocycle is nearly trivial.} Fix a vertex $j_0$ and a maximal tree in the $1$-skeleton of $\cN$. Define $v_{j_0}=1$ and $v_j=u_{jk}v_k$ when $(j,k)$ is an edge of the tree and $k$ lies on the path from $j_0$ to $j$. Let $(j,k)$ be any edge. The closed edge path that runs along the tree from $j_0$ to $k$, then to $j$, then back along the tree is null-homotopic in $\cN$. By the presentation of the edge path group, the corresponding product $v_j^{-1}u_{jk}v_k$ is, after the insertion of cancelling pairs, a product of at most $C$ conjugates of elements $(u_{j'k'}u_{k'l'}u_{l'j'})^{\pm1}$ with $V_{j'k'l'}\ne\emptyset$. Bi-invariance and \eqref{eq-cocycle} give $d(v_j^{-1}u_{jk}v_k,1)\le C\kappa$. This is the only place where $\pi_1(M)=1$ is used. Choose $\lambda_{jk}\in\U(1)$ with $|v_j^{-1}u_{jk}v_k-\lambda_{jk}|\le C\kappa$. Now replace $s_j$ by $s_j\circ\Ad(v_j)$, $a_j$ by $v_j^{-1}a_jv_j$ and $g_{jk}$ by $h_{jk}=v_j^{-1}g_{jk}v_k$. Then \eqref{eq-gauge} still holds, and by \eqref{eq-const}
\begin{equation}\label{eq-near}
 \|h_{jk}-\lambda_{jk}\|_{L^2(V_{jk})}\le C\kappa .
\end{equation}

\emph{Step 4: comparison of the trivializations.} Let $(e_\alpha)$ be an orthonormal basis of $M_r(\C)$, with $r^2$ elements. For $h\in\U(r)$ one has $\Tr\Ad(h)=|\tr h|^2$. For $\lambda\in\U(1)$, $|h-\lambda|^2=2-\frac2r\operatorname{Re}(\bar\lambda\tr h)\ge2(1-\frac1r|\tr h|)$, and $1-y^2\le2(1-y)$ for $0\le y\le1$. Therefore at each point of $V_{jk}$
\begin{align}
 \frac1{r^2}\sum_\alpha\langle s_j(e_\alpha),s_k(e_\alpha)\rangle&=\frac{|\tr h_{jk}|^2}{r^2}\in[0,1],&
 1-\frac{|\tr h_{jk}|^2}{r^2}&\le|h_{jk}-\lambda_{jk}|^2,\label{eq-gram}\\
 \frac1{r^2}\sum_\alpha|s_j(e_\alpha)-s_k(e_\alpha)|^2&\le2|h_{jk}-\lambda_{jk}|^2,&
 \frac1{r^2}\sum_\alpha|\nabla s_j(e_\alpha)|^2&\le2|a_j|^2.\label{eq-diff}
\end{align}
The last inequality holds because $\sum_\alpha|[b,e_\alpha]|^2$ is the squared Hilbert--Schmidt norm of $\ad b$ on $M_r(\C)$, which equals $2r\tr(bb^*)-2|\tr b|^2\le2r^2|b|^2$.

\emph{Step 5: test sections.} Choose real $\chi_j\in C_c^\infty(B_j)$ with $\sum_j\chi_j^2=1$, and define
\[
 T\colon L^2(M)\otimes M_r(\C)\to L^2(M,\cA),\qquad T(X)=\sum_j\chi_j^2\,s_j(X).
\]
Then $T=QT'$, where $T'(X)=(\chi_js_j(X))_j$ is an isometry into $\bigoplus_jL^2(B_j,\cA)$, and $Q((\psi_j)_j)=\sum_j\chi_j\psi_j$ is the adjoint of the isometry $\psi\mapsto(\chi_j\psi|_{B_j})_j$. So $\|T\|\le1$, hence $TT^*\le1$ and
\begin{equation}\label{eq-trace}
 \Tr e^{-tL_A}\ \ge\ \Tr\bigl(T^*e^{-tL_A}T\bigr).
\end{equation}
The same formula defines a map with norm at most $1$ on forms. Let $(\varphi_i)_{i\ge1}$ be an orthonormal basis of $L^2(M)$ of real eigenfunctions of $L_0$, with eigenvalues $\lambda_i$, and put $\psi_{i\alpha}=T(\varphi_i\otimes e_\alpha)$,
\[
 X_i=\frac1{r^2}\sum_\alpha\|\psi_{i\alpha}\|^2,\qquad Y_i=\frac1{r^2}\sum_\alpha\langle\psi_{i\alpha},L_A\psi_{i\alpha}\rangle=\frac1{2r^2}\sum_\alpha\|\nabla\psi_{i\alpha}\|^2 .
\]
By \eqref{eq-gram}, $X_i=\int\varphi_i^2\sum_{j,k}\chi_j^2\chi_k^2\,r^{-2}|\tr h_{jk}|^2\,dv$, so by \eqref{eq-near}
\begin{equation}\label{eq-X}
 1-C_i\kappa^2\le X_i\le1 .
\end{equation}
Here and below $C_i$ depends in addition on $\varphi_i$. Next,
\[
 \nabla\psi_{i\alpha}=T(d\varphi_i\otimes e_\alpha)+\varphi_i\sum_jd(\chi_j^2)\,s_j(e_\alpha)+\varphi_i\sum_j\chi_j^2\,\nabla s_j(e_\alpha).
\]
The first term contributes at most $\|d\varphi_i\|^2=2\lambda_i$ to $r^{-2}\sum_\alpha\|\cdot\|^2$. Since $\sum_jd(\chi_j^2)=0$, at a point $x\in B_k$ the second term is $\varphi_i\sum_jd(\chi_j^2)(s_j(e_\alpha)-s_k(e_\alpha))$, the sum being over those $j$ with $x\in B_j$. Splitting $M$ into measurable pieces according to a choice of such $k$, we see from \eqref{eq-diff} and \eqref{eq-near} that it contributes at most $C_i\kappa^2$; so does the third term, by \eqref{eq-diff} and \eqref{eq-gauge}. Hence
\begin{equation}\label{eq-Y}
 Y_i\le\bigl(\sqrt{\lambda_i}+C_i\kappa\bigr)^2 .
\end{equation}
By the spectral theorem and Jensen's inequality, $\langle\psi,e^{-tL_A}\psi\rangle\ge\|\psi\|^2\exp(-t\langle\psi,L_A\psi\rangle/\|\psi\|^2)$ for $\psi\ne0$. The function $(X,Y)\mapsto Xe^{-tY/X}$ on $X>0$, $Y\ge0$ is convex and homogeneous of degree $1$, hence subadditive; the indices with $\psi_{i\alpha}=0$ contribute nothing to $X_i$ and $Y_i$, and by \eqref{eq-X} we have $X_i>0$ for the finitely many $i$ considered below when $\kappa$ is small. So \eqref{eq-trace} yields, for every $J$,
\[
 r^{-2}\Tr e^{-tL_A}\ \ge\ \sum_{i\le J}X_i\,e^{-tY_i/X_i}.
\]
Choose $J$ with $\sum_{i>J}e^{-t\lambda_i}\le\varepsilon/2$. By \eqref{eq-X} and \eqref{eq-Y} the right-hand side is at least $\sum_{i\le J}e^{-t\lambda_i}-\varepsilon/2$ as soon as $\kappa\le\kappa_0(M,g,t,\varepsilon)$.
\end{proof}

For a Hermitian bundle $W$ with metric connection on a closed Riemannian manifold and a smooth real potential $s$, let $H=(\nabla^*\nabla+s)/2$. Write $p_t$ for the scalar heat kernel of $L_0$ and $\E_{x,t}$ for expectation on a Brownian bridge of duration $t$ from $x$ to $x$. The integrated Feynman--Kac formula is
\begin{equation}\label{eq-FK}
 \Tr e^{-tH}=\int_M p_t(x,x)\,\E_{x,t}\left[e^{-\frac12\int_0^t s(b_u)\,du}
                 \tr\bigl(/\!/_t(b)^{-1}\bigr)\right]dv(x),
\end{equation}
where $/\!/_t$ denotes stochastic parallel transport. For precision, the pinned heat kernel formula in \cite[Theorem~8.6(a)]{GueneysuThesis} holds for almost every pair of endpoints. To obtain \eqref{eq-FK}, use the half-time Hilbert--Schmidt identity \cite[Theorem~8.8(a)]{GueneysuThesis}: write the trace as the integral over $(x,y)$ of the fibre trace of $K_{t/2}(x,y)K_{t/2}(y,x)$. Substitute the pinned formula for both factors. Conditional on the midpoint $y$, the two half-bridges are independent, and their transports compose. The density of the midpoint of the bridge from $x$ to $x$ is $p_{t/2}(x,y)p_{t/2}(y,x)/p_t(x,x)$. Integration gives \eqref{eq-FK}; unitarity, bounded $s$, and compactness justify the integrations. A construction with piecewise geodesic loops is given in \cite[Theorem~8.1]{BaerPfaeffle}. For $W=\cA$ the parallel transport along a loop $b$ is $\Ad(\Hol_b)$, with $\Hol_b$ in the projective unitary group of $\cA_x$, and its trace is $|\tr\Hol_b|^2$, which lies between $0$ and $r^2$. Put
\[
 D_t(A)=\int_Mp_t(x,x)\,\E_{x,t}\Bigl[1-\frac{|\tr\Hol_b|^2}{r^2}\Bigr]dv(x)\ \ge\ 0 .
\]

\begin{corollary}\label{cor-heat}
\begin{enumerate}[label=(\roman*)]
\item $D_t(A)=\Tr e^{-tL_0}-r^{-2}\Tr e^{-tL_A}$. If $\pi_1(M)=1$, then for all $t,\varepsilon>0$ there is $\kappa_0>0$ with $D_t(A)\le\varepsilon$ whenever $\kappa(A)\le\kappa_0$, for all $r$.
\item Let $K$ be a Hermitian line bundle with unitary connection and $s\in C^\infty(M,\R)$. For the operators $L^{K,s}_A=\frac12(\nabla^*\nabla+s)$ on $K\otimes\cA$ and $L^{K,s}_0=\frac12(\nabla^*\nabla+s)$ on $K$,
\[
 \bigl|r^{-2}\Tr e^{-tL^{K,s}_A}-\Tr e^{-tL^{K,s}_0}\bigr|\le e^{\frac t2\|s\|_\infty}D_t(A).
\]
\end{enumerate}
\end{corollary}
\begin{proof}
Use the trace identity \eqref{eq-FK}. For (i) use $W=\cA$, $s=0$, and Proposition~\ref{prop-lower}. For (ii), the parallel transport in $K\otimes\cA$ is that of $K$, a complex number of absolute value $1$, times $\Ad(\Hol_b)$; subtract the formula for $K$.
\end{proof}

That $D_t(A)\ge0$ is the diamagnetic inequality of Hess, Schrader and Uhlenbrock \cite[(1.1)]{HSU}.

\section{Simply connected surfaces}\label{sec-gap}
Let $(S,\omega)$ be a compact K\"ahler surface, and let $p_g=h^0(S,K_S)=h^2(S,\OO_S)$. By a bundle of matrix algebras of degree $r$ on $S$ we mean a holomorphic bundle of algebras $\cA$ that is locally isomorphic to $M_r(\OO_S)$; it belongs to a holomorphic $\PGL_r(\C)$-bundle. By a Hermite--Einstein connection on $\cA$ we mean a $\PU(r)$-connection $A$, on a reduction of this $\PGL_r(\C)$-bundle to $\PU(r)$, whose $(0,1)$-part is the holomorphic structure of $\cA$ and whose curvature $F$, of type $(1,1)$, satisfies $\Lambda F=0$. If $E$ is a holomorphic vector bundle with a Hermite--Einstein metric, the induced connection on $\cA=\End E$ is Hermite--Einstein, and $F$ is the trace-free part of the curvature of $E$. Since $F$ is anti-self-dual and $\Tr(\ad a\,\ad b)=2r\tr(ab)$ for trace-free $a,b$,
\begin{equation}\label{eq-energy}
 c_2(\cA)=\frac1{8\pi^2}\int_S\Tr(\ad F\wedge\ad F)=\frac{2r}{8\pi^2}\int_S\tr(F\wedge F)=\frac{r^2}{4\pi^2}\,\kappa(A)^2 .
\end{equation}

\begin{lemma}\label{lem-weitzenboeck}
Let $\cA$ be a bundle of matrix algebras on $S$ with a Hermite--Einstein connection. Holomorphic sections of $\cA$ are parallel. There is a function $s\in C^\infty(S,\R)$, depending only on $(S,\omega)$, such that the $\bar\partial$-Laplacian on $\Omega^{0,2}(\cA)$ equals $\frac12(\nabla^*\nabla+s)$, where $\nabla$ is the connection on $\Lambda^{0,2}\otimes\cA$ induced by the Levi-Civita connection and $A$; on $\Omega^{0,2}(S)$ the $\bar\partial$-Laplacian is given by the same formula with the same $s$.
\end{lemma}
\begin{proof}
Let $D=D'+D''$ be the covariant derivative of $\cA$, and $\Theta$ its curvature, of type $(1,1)$ with $i\Lambda\Theta=0$. For a Hermitian bundle $W$ with metric connection on a K\"ahler manifold, $\nabla^*\nabla=\nabla'^*\nabla'+\nabla''^*\nabla''$ and $\nabla'^*\nabla'-\nabla''^*\nabla''=\pm i\Lambda F_W$, with a universal sign. For $W=\cA$ this gives $\nabla''^*\nabla''=\frac12\nabla^*\nabla$, hence the first assertion. By the Bochner--Kodaira--Nakano identity, $\Delta''=\Delta'+[i\Theta,\Lambda]$. On $\varphi\in\Omega^{0,2}(\cA)$ we have $\Lambda\varphi=0$ and $\Theta\wedge\varphi\in\Omega^{1,3}=0$, so $\Delta''\varphi=\Delta'\varphi=D'^*D'\varphi$. The Levi-Civita connection preserves types and has no torsion, and $\Lambda^{1,0}\otimes\Lambda^{0,2}\to\Lambda^{1,2}$ is an isometry. So $D'^*D'=\nabla'^*\nabla'$ on sections of $W=\Lambda^{0,2}\otimes\cA$. Here $F_W=F_{\Lambda^{0,2}}\otimes1+1\otimes\Theta$, so $\pm i\Lambda F_W=\pm i\Lambda F_{\Lambda^{0,2}}=:s$ is a real function that depends only on $(S,\omega)$.
\end{proof}

\begin{proposition}\label{prop-sections}
Let $(S,\omega)$ be a compact K\"ahler surface with $\pi_1(S)=1$. For every $\eta\in(0,1)$ there is $\delta=\delta(S,\omega,\eta)>0$ such that $h^0(S,\cA)\ge(1-\eta)r^2$ for every $r\ge1$ and every bundle of matrix algebras $\cA$ of degree $r$ that has a Hermite--Einstein connection and satisfies $c_2(\cA)<\delta r^2$.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem-weitzenboeck} and Hodge theory, $H^2(S,\cA)$ is the kernel of $L^{K,s}_A\ge0$ with $K=\Lambda^{0,2}$, and $H^2(S,\OO_S)$ is the kernel of $L^{K,s}_0\ge0$. Choose $t$ with $\Tr e^{-tL^{K,s}_0}\le p_g+\eta/4$, and then, by Corollary~\ref{cor-heat}(i), $\kappa_0>0$ such that $e^{\frac t2\|s\|_\infty}D_t(A)\le\eta/4$ whenever $\kappa(A)\le\kappa_0$; here $\pi_1(S)=1$ is used. If $\kappa(A)\le\kappa_0$, then Corollary~\ref{cor-heat}(ii) gives
\[
 h^2(S,\cA)\le\Tr e^{-tL^{K,s}_A}\le\bigl(p_g+\tfrac\eta2\bigr)r^2 .
\]
Since $\ch(\cA)=(r^2,0,-c_2(\cA))$ and $h^1(\OO_S)=0$, Riemann--Roch gives $\chi(\cA)=(1+p_g)r^2-c_2(\cA)$. Therefore
\[
 h^0(S,\cA)\ \ge\ \chi(\cA)-h^2(S,\cA)\ \ge\ \bigl(1-\tfrac\eta2\bigr)r^2-c_2(\cA).
\]
By \eqref{eq-energy} the proposition holds with $\delta=\min(\kappa_0^2/4\pi^2,\eta/2)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-gap}]
Let $E$ be $\omega$-polystable of rank $r$. By the theorem of Donaldson \cite[main theorem, projective surfaces]{Donaldson} and Uhlenbeck--Yau \cite[main theorem]{UhlenbeckYau} (also \cite[Theorem~0.1, $G=\mathrm{GL}_r$]{AnchoucheBiswas}) it carries a Hermite--Einstein metric. If $\Delta(E)=c_2(\End E)<\delta r^2$ with $\delta=\delta(S,\omega,\eta)$, then $h^0(\End E)\ge(1-\eta)r^2$ by Proposition~\ref{prop-sections}. Write $E=\bigoplus_iE_i\otimes\C^{m_i}$ with $E_i$ stable of the same slope and pairwise non-isomorphic. Then $\sum_im_i^2\ge(1-\eta)r^2$ and $\sum_im_i\rk E_i=r$, so some $m_i$ is at least $(1-\eta)r>r/2$; this forces $\rk E_i=1$, and $E\simeq E_i^{\oplus m_i}\oplus E'$.

If $E$ is stable and locally free of rank $r\ge2$, the conclusion is impossible, so $\Delta(E)\ge\sigma r^2$ with $\sigma=\delta(S,\omega,\frac14)$. If $E$ is stable and torsion-free, then $E^{**}$ is stable and locally free, and $\Delta(E)=\Delta(E^{**})+2r\,\ell(E^{**}/E)$.
\end{proof}

\begin{remark}
The constant $\sigma$ is not explicit: it depends on the geometry of a cover of $S$ by convex balls, on the combinatorics of a null-homotopy of each edge loop in its nerve, and on finitely many eigenfunctions. If $E$ is semistable and torsion-free, Theorem~\ref{thm-gap} can be applied to the reflexive hull of the graded sheaf of a Jordan--H\"older filtration of $E$, whose discriminant is at most $\Delta(E)$.
\end{remark}

\begin{remark}\label{rem-linear}
In Theorem~\ref{thm-gap} one may take $\delta=\sigma\eta/(1+4\sigma)$, with the $\sigma$ of its last assertion. Let $E=\bigoplus_iE_i$ be polystable with $E_i$ stable of rank $r_i$, and put $\xi_i=c_1(E_i)/r_i$. Then
\[
 \frac{\Delta(E)}r=\sum_i\frac{\Delta(E_i)}{r_i}-\sum_{i<j}\frac{r_ir_j}r(\xi_i-\xi_j)^2 ,
\]
and $(\xi_i-\xi_j)^2\le0$ by the Hodge index theorem, as $(\xi_i-\xi_j)\cdot\omega=0$. If $E_i$ and $E_j$ are non-isomorphic line bundles, then $(\xi_i-\xi_j)^2\le-1$, because $c_1\colon\operatorname{Pic}(S)\to H^2(S,\Z)$ is injective and $H^2(S,\Z)$ is torsion-free. Let $l$ be the number of summands $E_i$ of rank $1$ and $m$ the largest number of isomorphic ones among them. It follows that $\Delta(E)\ge\sigma r(r-l)+\frac12l(l-m)$. So $\Delta(E)<\delta r^2$ implies first $l>(1-\frac\delta\sigma)r>\frac r2$, then $l-m<2\delta r^2/l<4\delta r$, and hence $m>(1-\frac\delta\sigma-4\delta)r=(1-\eta)r$.
\end{remark}

\begin{remark}
In dimension $n\ge3$ the inequality $\Delta(E)\cdot H^{n-2}\ge\sigma r^2$ does not hold on all simply connected varieties. On $\mathbf P^n$ the kernel $M_d$ of $H^0(\OO(d))\otimes\OO\to\OO(d)$ is stable for $d\gg0$ by \cite[Proposition~C]{ELM}, and with $r=\rk M_d$ one has $\Delta(M_d)\cdot H^{n-2}=(r+1)d^2\sim(n!)^{2/n}r^{1+2/n}$. Proposition~\ref{prop-lower} and Corollary~\ref{cor-heat} hold in all dimensions; what is lost is the estimate of $h^0(\End E)$ by Riemann--Roch.
\end{remark}

\section{Finite fundamental groups and Azumaya algebras}\label{sec-finite}
\begin{theorem}\label{thm-finite}
Let $(S,\omega)$ be a compact K\"ahler surface whose fundamental group is finite, of order $N$, and let $f\colon\tilde S\to S$ be its universal cover. There is $\sigma>0$ with the following property. Let $\cA$ be a bundle of matrix algebras of degree $r$ on $S$ that has a Hermite--Einstein connection and satisfies $H^0(S,\cA)=\C$. Then either $c_2(\cA)\ge\sigma r^2$, or $f^*\cA\simeq M_r(\OO_{\tilde S})$, $c_2(\cA)=0$ and $r^2\le N$.
\end{theorem}
Pulling back to the simply connected cover gives many parallel endomorphisms. The deck group can permute the simple blocks of their algebra, but simplicity downstairs and the dimension estimate leave only one full matrix block; its projective representation then bounds the exceptional rank.

\begin{proof}
Let $G=\pi_1(S)$. The pull-back of the connection to $f^*\cA$ is Hermite--Einstein for $f^*\omega$, and $c_2(f^*\cA)=N\,c_2(\cA)$. Put $\sigma=\frac1N\delta(\tilde S,f^*\omega,\frac14)$, and assume $c_2(\cA)<\sigma r^2$. By Proposition~\ref{prop-sections} and Lemma~\ref{lem-weitzenboeck}, $B=H^0(\tilde S,f^*\cA)$ has dimension at least $\frac34r^2$ and consists of parallel sections. The connection preserves the adjoint operation of the fibres. So, for any $x\in\tilde S$, evaluation at $x$ identifies $B$ with a $*$-subalgebra of $(f^*\cA)_x\simeq M_r(\C)$. Hence $B$ is a product of matrix algebras $M_{m_1}(\C)\times\dots\times M_{m_k}(\C)$ with central idempotents $\epsilon_1,\dots,\epsilon_k$; let $m_i\rho_i$ be the rank of $\epsilon_i$, so $\sum_im_i\rho_i=r$. The group $G$ acts on $B$, and $B^G=H^0(S,\cA)=\C$. The sum of the $\epsilon_i$ in an orbit of $G$ is an invariant idempotent, so $G$ permutes the $\epsilon_i$ transitively. Therefore $m_i=m$ and $\rho_i=\rho$ for all $i$, $r=km\rho$, and
\[
 km^2=\dim B\ge\tfrac34r^2=\tfrac34k^2m^2\rho^2,\qquad\text{so}\qquad k\rho^2\le\tfrac43 .
\]
So $k=\rho=1$, $B\simeq M_r(\C)$, and evaluation $B\otimes\OO_{\tilde S}\to f^*\cA$ is an isomorphism. In particular $c_2(\cA)=0$. The automorphisms of $B\simeq M_r(\C)$ given by the elements of $G$ are inner, $b\mapsto u_gbu_g^{-1}$, so the $u_g$ form a projective representation of $G$. Its commutant is $B^G=\C$. A projective representation of a finite group is completely reducible, so this one is irreducible; by Burnside's theorem the $N$ elements $u_g$ span $M_r(\C)$, and $r^2\le N$.
\end{proof}

\begin{corollary}\label{cor-azumaya}
Let $(S,H)$ be a polarized smooth complex projective surface whose fundamental group is finite, of order $N$. There is $\sigma>0$ such that $c_2(\cA)\ge\sigma r^2$ for every Azumaya algebra $\cA$ of degree $r$ on $S$ whose generic fibre is a division algebra, with the exception of those that become isomorphic to $M_r(\OO)$ on the universal cover; for these $r\le\sqrt N$ and $c_2(\cA)=0$. If $\pi_1(S)=1$, then $c_2(\cA)\ge\sigma r^2$ for all of them with $r\ge2$.
\end{corollary}
\begin{proof}
Let $P$ be the $\PGL_r$-bundle of $\cA$. The generic fibre of $\cA$ has no non-trivial right ideals, so $P$ has no reduction to a proper parabolic subgroup over any non-empty open set. So $P$ is stable for every polarization and has a Hermite--Einstein connection \cite[Theorem~0.1]{AnchoucheBiswas}, following \cite[Introduction, p.~21]{RamanathanSubramanian}. The finite-dimensional $\C$-algebra $H^0(S,\cA)$ has no zero divisors, so it is $\C$. Apply Theorem~\ref{thm-finite}.
\end{proof}

The matrix-algebra theorem first isolates the stable sheaves with zero discriminant. Dell's quotient formula reduces the remaining slope calculation to the simply connected cover, where the integral N\'eron--Severi lattice makes the Hodge-index defect uniformly positive away from the equality slopes.

\begin{proof}[Proof of Theorem~\ref{thm-lepotier}(i)]
Let $\omega$ be a K\"ahler form in the class $c_1(H)$ and $\sigma_0$ the constant of Theorem~\ref{thm-finite}. Let $E$ be $\mu_H$-stable and torsion-free of rank $r$. Then $E^{**}$ is stable and locally free, so it has a Hermite--Einstein metric and $H^0(S,\End E^{**})=\C$. If $c_2(\End E^{**})\ge\sigma_0r^2$, then $\Delta(E)\ge\Delta(E^{**})\ge\sigma_0r^2$. Otherwise $f^*\End E^{**}\simeq M_r(\OO_{\tilde S})$, $\Delta(E^{**})=0$ and $r\le\sqrt N$. The idempotents of rank one in $M_r(\C)$ cut out of $f^*E^{**}$ line bundles isomorphic to each other, so $f^*E^{**}\simeq L^{\oplus r}$. If $E\ne E^{**}$, then $\Delta(E)=2r\,\ell(E^{**}/E)\ge2r\ge\frac2{\sqrt N}r^2$. So the first assertion holds with $\sigma=\min(\sigma_0,\frac2{\sqrt N})$.

By \cite[Proposition~4.11]{Dell}, $\Phi_{S,H}=\Phi_{\tilde S,f^*H}$. So for the second assertion we may assume that $\pi_1(S)=1$ and $f$ is the identity. Let $x\in\frac1e\Z$. Then $xc_1(H)\in\NS(S)$ is the class of a line bundle $L$, with $\mu_H(L)=x$ and $\ch_2(L)/H^2=\frac{x^2}2$; so $\Phi_{S,H}(x)=\frac{x^2}2$. Now let $F$ be $\mu_H$-semistable and torsion-free of slope $\mu\notin\frac1e\Z$, and let $F_j$ be its stable torsion-free Jordan--H\"older factors, of rank $r_j$ and slope $\mu$. If $r_j\ge2$, then by the Hodge index theorem
\[
 \frac{\ch_2(F_j)}{H^2r_j}=\frac{c_1(F_j)^2-\Delta(F_j)}{2H^2r_j^2}\le\frac{\mu^2}2-\frac\sigma{2H^2} .
\]
If $r_j=1$, put $D=c_1(F_j)-\mu c_1(H)\in\NS(S)\otimes\Q$. Then $D\cdot H=0$, and $D\ne0$ because $\mu\notin\frac1e\Z$. So $D^2=c_1(F_j)^2-\frac1{H^2}(c_1(F_j)\cdot H)^2$ is a negative number in $\frac1{H^2}\Z$, and
\[
 \frac{\ch_2(F_j)}{H^2}\le\frac{c_1(F_j)^2}{2H^2}=\frac{\mu^2}2+\frac{D^2}{2H^2}\le\frac{\mu^2}2-\frac1{2(H^2)^2} .
\]
Put $\sigma'=\min\bigl(\frac\sigma{2H^2},\frac1{2(H^2)^2}\bigr)$. Adding up, $\ch_2(F)/(H^2\rk F)\le\frac{\mu^2}2-\sigma'$. Since $\frac1e\Z$ is closed and discrete, $\Phi_{S,H}(x)\le\frac{x^2}2-\sigma'$ for all real $x\notin\frac1e\Z$.
\end{proof}

\section{Infinite profinite completion}
Elementary transformations along a fixed curve provide the starting construction; see Nakashima's earlier use of this method \cite[Example~3.4, p.~157]{NakashimaCY}. Here the ambient bundle comes from a finite cover. A general quotient along the curve eliminates all slope-zero subbundles, and a count of the negative integral degrees forces a stable factor of large rank. The same decomposition bounds its discriminant linearly; no stability assertion for the whole elementary transform is needed.

\begin{proof}[Proof of Theorem~\ref{thm-lepotier}(ii)]
By hypothesis $\pi_1(S)$ has finite quotients $G$ of arbitrarily large order $r$. Fix $G$, let $f\colon S'\to S$ be the corresponding connected Galois cover, and $V=f_*\OO_{S'}$, a flat unitary bundle of rank $r$. Then $V=\bigoplus_\rho V_\rho\otimes\rho^\vee$, where $\rho$ runs over the irreducible representations of $G$ and $V_\rho$ is the associated flat bundle; the $V_\rho$ are stable of degree $0$ and pairwise non-isomorphic. So $V$ is polystable with $c_1(V)\equiv0$ and $\ch_2(V)=0$, and its saturated subsheaves of slope $0$ are the bundles $\bigoplus_\rho V_\rho\otimes U_\rho$ with subspaces $U_\rho\subset\rho^\vee$.

Choose $m$ sufficiently large so that $mH$ is very ample and $1+((mH)^2+mH\cdot K_S)/2\ge1$. Bertini and adjunction give a smooth connected curve $C\in|mH|$ of that genus $g$. Choose a line bundle $Q$ on $C$ of degree $d=2g$. These choices do not depend on $G$. The restrictions $V_\rho|_C$ are flat unitary, hence polystable of degree $0$. Therefore $H^1(C,V_\rho^\vee\otimes Q(-y))=0$ for all $y\in C$; so $V^\vee|_C\otimes Q$ is globally generated, and
\[
 \dim\Hom(V_\rho|_C,Q)=(g+1)\dim\rho .
\]
An element $\phi\in\Hom(V|_C,Q)=\bigoplus_\rho\Hom\bigl(\rho^\vee,\Hom(V_\rho|_C,Q)\bigr)$ in general position has injective components. The general map is everywhere surjective when $r\ge2$: at any point of $C$, vanishing on the whole fibre imposes $r$ independent linear conditions by global generation. The incidence variety of such pairs of a point and a map thus projects to a proper closed subset of the space of maps. Both open conditions hold simultaneously. Let $E=\ker(V\to V|_C\xrightarrow{\phi}Q)$. Then
\begin{equation}\label{eq-E}
 \rk E=r,\qquad \mu_H(E)=-\frac mr,\qquad \ch_2(E)=\frac{m^2H^2}2-d .
\end{equation}

Let $G_1,\dots,G_k$ be the Harder--Narasimhan factors of $E$ for $\mu_H$, with ranks $r_i$ and slopes $\mu_1>\dots>\mu_k$. First, $\mu_1<0$: the maximal destabilizing subsheaf $E_1\subset E\subset V$ has slope at most $0$, and if it had slope $0$, its saturation in $V$ would be $W=\bigoplus V_\rho\otimes U_\rho\ne0$, equal to $E_1$ outside a finite set of points; then $\phi|_{W|_C}$ would vanish at almost all points of $C$, hence be zero, against the injectivity of the components of $\phi$. Secondly, $\mu_k\ge-m$: the subsheaf $V(-C)\subset E$ is semistable of slope $-m$ and has full rank, so its image in the torsion-free quotient $G_k$ has full rank and slope at least $-m$, and $\mu_k$ is at least the slope of this image. So $\mu_i\in[-m,0)$ for all $i$, and $\sum_ir_i|\mu_i|=m$.

Refine this filtration by Jordan--H\"older filtrations and write $F_j$ for its stable torsion-free factors, $s_j$ for their ranks and $\nu_j$ for their slopes. The integers $-H\cdot c_1(F_j)$ are positive and sum to $mH^2$. There are therefore at most $mH^2$ factors. One has rank $s\ge r/(mH^2)$, and its slope $\nu$ satisfies $0<-s\nu\le m$. The positivity of each term also controls its discriminant. Put
\[
 b_j=H^2s_j\nu_j^2-2\ch_2(F_j).
\]
The Hodge index theorem and the Bogomolov inequality give $b_j\ge\Delta(F_j)/s_j\ge0$. Since $|\nu_j|\le m$ and $\sum_j s_j|\nu_j|=m$, equation~\eqref{eq-E} yields
\[
 \sum_j b_j\le H^2m^2-2\ch_2(E)=2d .
\]
For the factor of rank $s$, let $W=F_j^{**}$. It is locally free and stable with the same first Chern class. Taking the double dual decreases the discriminant by $2s\,\ell(W/F_j)$. Consequently $0\le\Delta(W)\le2ds$ and $-m/s\le\mu_H(W)<0$. Since $r$ is unbounded, so is $s$. Moreover $\ch_2(W)\ge\ch_2(F_j)\ge-d$, while the Hodge index theorem gives $\ch_2(W)\le H^2s\nu^2/2\le H^2m^2/(2s)$. Thus $\ch_2(W)/(H^2s)\to0$ along any such sequence of increasing ranks. The dual bundles are stable, have positive slopes $-\nu$, and have the same second Chern character. The upper bound $\Phi_{S,H}(x)\le x^2/2$ gives both one-sided assertions.

\end{proof}

\section*{Authorship and license}
Most of Sections 1--4 was written by Claude Opus~5.5 (Anthropic) at effort max. The abstract, Section~1.1 and Section~5 were written by GPT-6 Astra (OpenAI), ChatGPT Pro mode, which also edited the whole. Gemini~4 Neon (Google) at extra high effort proofread the paper. No human has checked this paper. This paper is dedicated to the public domain under \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0 Universal}.

{\raggedright

}
\end{document}